\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{e13-nonremovable-hexagons}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{e13-nonremovable-hexagons}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace,tikz}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Problem,sibling=theorem,style=definition]{problem}

\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{problem}{Problem}{Problems}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{e13-nonremovable-hexagons}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\Cals}{\mathcal{C}}
\newcommand{\Col}{\operatorname{Col}}
\newcommand{\Vecset}{\operatorname{Vec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\defect}{\operatorname{df}}
\newcommand{\chint}{\operatorname{ch}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cU}{\mathcal{U}_{0}}
\newcommand{\Estar}{\mathcal{E}_{*}}
\newcommand{\Gpr}{\Gamma_{\mathrm{pr}}}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\word}[1]{\texttt{#1}}
\newcommand{\dotin}{\bullet}

\expandafter\def\csname paper@CS10\endcsname{%
  Miroslav Chladn\'y and Martin \v{S}koviera.
  \href{https://doi.org/10.37236/304}{\emph{Factorisation of snarks}}.
  Electron.~J. Combin. \textbf{17}(1) (2010), R32.}
\expandafter\def\csname paper@FV15\endcsname{%
  Miquel \`Angel Fiol and Joan Vilaltella.
  \href{https://doi.org/10.37236/3629}{%
    \emph{Some results on the structure of multipoles in the study of snarks}}.
  Electron.~J. Combin. \textbf{22}(1) (2015), P1.45.}
\expandafter\def\csname paper@KMN13\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a and Roman Nedela.
  \href{https://doi.org/10.1016/j.ejc.2012.07.019}{%
    \emph{6-decomposition of snarks}}.
  European J.~Combin. \textbf{34}(1) (2013), 111--122.}
\expandafter\def\csname paper@KMNS24\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and
  Martin \v{S}koviera.
  \href{https://doi.org/10.37236/12333}{%
    \emph{Cubic graphs with colouring defect 3}}.
  Electron.~J. Combin. \textbf{31}(2) (2024), P2.6.}
\expandafter\def\csname paper@Ste15\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.21798}{%
    \emph{1-factor and cycle covers of cubic graphs}}.
  J.~Graph Theory \textbf{78}(3) (2015), 195--206.}
\newcommand{\paperreference}[1]{\csname paper@#1\endcsname}

\title[Graph Puzzles IV.3-preview: Colour sets of cubic 6-poles]
{Graph Puzzles IV.3-preview: Unrealisable colour sets of cubic 6-poles and non-removable hexagons in snarks}
\author{Nikolay Ulyanov + AI-Slop}
\date{7 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.3-preview: Unrealisable colour sets of cubic 6-poles and non-removable hexagons in snarks},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  pdfsubject={Colour sets of cubic 6-poles and non-removable hexagons in snarks},
  colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
In their study of $6$-decompositions of snarks, Karab\'a\v{s},
M\'a\v{c}ajov\'a and Nedela (2013) determined the unique minimal
set-complete family of $38$ Kempe-closed colour sets of degree $6$,
leaving the realisability of $29$ sets $\cE_0,\ldots,\cE_{28}$ open.
Counting $3$-edge-colourings under Kempe switches, we prove that every
ordered cubic $6$-pole whose colour set is contained in $\cE_{13}$,
$\cE_{14}$, $\cE_{15}$, $\cE_{16}$, or $\cE_{28}$ is uncolourable.
Thus these five Kempe-closed colour sets and all of their nonempty
subsets are unrealisable, answering Problems~1 and~2 of that paper.
As a consequence, if $C$ is a $6$-cycle in a snark $G$ such that
$G-V(C)$ is $3$-edge-colourable, then $G$ has colouring defect $3$ and
$C$ is a core hexagon (formed by the three uncovered and three doubly
covered edges of some three perfect matchings of $G$). This answers
Problem~7.9 of Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and \v{S}koviera
(2024) in the negative and shows that a critical snark has colouring
defect $3$ if and only if it contains a $6$-cycle. Finally, we analyse
the $29$ unresolved sets with respect to colour-disjoint complements: besides the five unrealisable sets,
seventeen are disjoint from a permutation of one of the nine known
realisable sets in the family, the set-complement of $\cE_{25}$ is a
permutation of $\cE_{15}$ (so no $3$-edge-colourable $6$-pole has
colour set disjoint from $\cE_{25}$), and the remaining six form three
complementary pairs $(\cE_9,\cE_{23})$, $(\cE_{10},\cE_{22})$, and
$(\cE_{12},\cE_{21})$ up to permuting the six free ends, where any
$3$-edge-colourable $6$-pole whose colour set is disjoint from one
member must realise the corresponding permutation of the other.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

A cubic \emph{multipole} is a finite cubic graph-like structure whose
edges may have free ends, as arise when an edge cut is disconnected.
Every proper $3$-edge-colouring of an ordered $k$-pole induces a
colour vector on its $k$ free ends. Identifying colour vectors that
differ by a permutation of the three colours produces colour types,
and the \emph{colour set} $\Col(P)$ of the $k$-pole $P$ is the set of
all colour types realised by its $3$-edge-colourings. Two ordered
$k$-poles join along a $k$-edge-cut to form an uncolourable cubic
graph precisely when their colour sets are disjoint.

Karab\'{a}\v{s}, M\'{a}\v{c}ajov\'{a} and
Nedela~\bothcite[-0.4cm]{KMN13} showed that for $k\le 5$ every
Kempe-closed colour set of degree $k$ is realisable by a cubic
$k$-pole, and determined by computer a unique (up to permuting the six
free ends) minimal set-complete family $\cF$ of $38$ Kempe-closed
colour sets of degree $6$~\citep[Theorem~2 and Table~2]{KMN13}. Nine
of these sets, denoted $\cA_1,\ldots,\cA_9$, are realised by known
\emph{atomic} $6$-poles $A_1,\ldots,A_9$; the remaining $29$ sets are
labelled $\cE_0,\ldots,\cE_{28}$ in~\citep[Table~2]{KMN13}. They asked
whether there exists a Kempe-closed colour set of degree $6$ that is
unrealisable~\citep[Problem~1]{KMN13}, and specifically whether the
$29$ sets $\cE_0,\ldots,\cE_{28}$ are
realisable~\citep[Problem~2]{KMN13}.

Our first main theorem rules out five of these colour sets together
with all of their nonempty subsets, for arbitrary finite ordered cubic
$6$-poles (allowing free edges and disconnected multipoles).

\begin{theorem}\label{thm:five-obstructions}
Let $P$ be an ordered cubic $6$-pole. If
\[
  \Col(P)\subseteq\cE_i
  \qquad\text{for some }i\in\{13,14,15,16,28\},
\]
then $P$ is uncolourable.
\end{theorem}

\begin{corollary}\label{cor:kmn-problems}
None of the five Kempe-closed colour sets
$\cE_{13}$, $\cE_{14}$, $\cE_{15}$, $\cE_{16}$, and $\cE_{28}$ is
realisable by an ordered cubic $6$-pole, nor is any of their nonempty
subsets. In
particular, Kempe-closedness does not imply realisability in degree
$6$, answering \citep[Problem~1]{KMN13} in the affirmative and
\citep[Problem~2]{KMN13} in the negative.
\end{corollary}

The proof of \cref{thm:five-obstructions} encodes the $31$ admissible
colour types of degree $6$ by vertex pairs and perfect matchings of
$\{1,\ldots,6\}$. In this encoding, counting $\{1,2\}$-Kempe cubes of
colourings reduces to two elementary identities (\cref{lem:rect-sq}):
a \emph{rectangle rule} expressing the bichromatic counts as sums over
$4$-cycles of the bichromatic graph, and a \emph{square rule}
equating counts inside four-element pair sectors. The four sets
$\cE_{13},\cE_{14},\cE_{15},\cE_{16}$ share the same bichromatic graph,
a triangular prism with just three $4$-cycles; the bichromatic graph of
$\cE_{28}$ likewise has just three $4$-cycles. In four of the five
cases the resulting nonnegative rectangle counts $q_1,q_2,q_3$ satisfy
\[
  q_1=q_2+q_3,\qquad q_2=q_1+q_3,\qquad q_3=q_1+q_2,
\]
forcing $q_1=q_2=q_3=0$, and the fifth case ($\cE_{16}$) collapses
similarly.

The colour set $\cE_{13}$ also governs non-removable hexagons in
snarks. Following Karab\'{a}\v{s}, M\'{a}\v{c}ajov\'{a}, Nedela and
\v{S}koviera~\bothcite[-0.6cm]{KMNS24}, all graphs are finite, with parallel
edges and loops permitted, and a \emph{snark} is a $2$-connected cubic
graph admitting no proper $3$-edge-colouring. A \emph{$3$-array} of
perfect matchings in a cubic graph $G$ is a collection of three (not
necessarily distinct) perfect matchings of $G$. An edge is
\emph{uncovered} if it belongs to none of the three matchings and
\emph{simply covered} if it belongs to exactly one. The
\emph{colouring defect} (or simply \emph{defect}) $\defect(G)$,
introduced by Steffen~\bothcite{Ste15} as $\mu_3(G)$, is the minimum
number of uncovered edges over all $3$-arrays in $G$; a $3$-array
attaining this minimum is \emph{optimal}. The \emph{core} of a
$3$-array is the subgraph induced by the edges that are not simply
covered. Every snark satisfies $\defect(G)\ge 3$, and if
$\defect(G)=3$, then the core of every optimal $3$-array is an induced
$6$-cycle~\citep[Theorem~3.3]{KMNS24}, called a \emph{core hexagon}
(or \emph{hexagonal core}). A subgraph $H$ of a snark $G$ is
\emph{non-removable} if $G-V(H)$ is $3$-edge-colourable, and
\emph{removable} otherwise. A snark $G$ is \emph{critical} if every
pair of distinct adjacent vertices of $G$ is non-removable.

\begin{problem}[Problem~7.9 of {\citep{KMNS24}}]\label{prob:79}
Does there exist a snark $G$ with $\defect(G)=3$ containing a
$6$-cycle $C$ such that $G-V(C)$ is $3$-edge-colourable but $C$ is not
a core hexagon?
\end{problem}

Applying the $\cE_{13}$ case of \cref{thm:five-obstructions} together
with the square rule and a $4$-pole and $2$-pole inducedness analysis,
we answer \cref{prob:79} in the negative without needing to assume
$\defect(G)=3$ in advance.

\begin{theorem}\label{thm:problem79}
Let $G$ be a snark. If $C$ is a $6$-cycle in $G$ such that $G-V(C)$ is
$3$-edge-colourable, then $\defect(G)=3$ and $C$ is a core hexagon of
$G$.
\end{theorem}

\begin{corollary}\label{cor:critical}
Every $6$-cycle in a snark of colouring defect at least $4$ is
removable. Moreover, a critical snark has colouring defect $3$ if and
only if it contains a $6$-cycle, and every $6$-cycle in a critical
snark is a core hexagon.
\end{corollary}

In particular, every critical snark with colouring defect at least $4$
contains no $6$-cycle, and every critical snark of girth $6$ has
colouring defect $3$.

Returning to the $29$ unresolved colour sets $\cE_0,\ldots,\cE_{28}$
in~\citep[Table~2]{KMN13}, let $\Omega$ denote the set of all $31$
admissible colour types of degree $6$. We classify their complement
relations as follows.

\begin{theorem}\label{thm:catalogue-reduction}
The $29$ colour sets $\cE_0,\ldots,\cE_{28}$ in~\citep[Table~2]{KMN13}
partition into four classes as follows:
\begin{enumerate}
\item \emph{Five unrealisable sets:}
  $\cE_{13},\cE_{14},\cE_{15},\cE_{16},\cE_{28}$ admit no colourable
  ordered cubic $6$-pole $P$ with $\Col(P)\subseteq\cE_i$.
\item \emph{Seventeen sets with atomic complements:}
  for each $i\in\{0,\ldots,8,\allowbreak 11,\allowbreak 17,\ldots,20,\allowbreak 24,26,27\}$, there exist a
  permutation $\pi\in\Sym(6)$ of the free ends and a known
  realisable colour set $\cA_j\in\{\cA_1,\cA_2,\cA_3,\cA_5,\cA_8\}$
  such that $\cE_i\cap\pi(\cA_j)=\varnothing$.
\item \emph{One set with no colourable complement:}
  for $\tau=(1,4,5,6,3,2)$, the set-complement of $\cE_{25}$ equals
  $\tau(\cE_{15})$. Consequently, no ordered cubic $6$-pole $P$ with
  $\cE_{25}\subseteq\Col(P)$ is colour-disjoint from any colourable
  $6$-pole.
\item \emph{Three complementary pairs:}
  the remaining six sets satisfy
  $\rho(\cE_{23})=\Omega\setminus\cE_9$,
  $\rho(\cE_{22})=\Omega\setminus\cE_{10}$, and
  $\sigma(\cE_{21})=\Omega\setminus\cE_{12}$ for
  $\rho=(3,4,6,5,1,2)$ and $\sigma=(3,4,5,6,2,1)$. Moreover, if two
  colourable ordered cubic $6$-poles $P$ and $Q$ are colour-disjoint
  and satisfy $\cE_9\subseteq\Col(P)$ or
  $\Col(Q)\subseteq\rho(\cE_{23})$, then $\Col(P)=\cE_9$ and
  $\Col(Q)=\rho(\cE_{23})$, and analogously for $(\cE_{10},\cE_{22})$
  and $(\cE_{12},\cE_{21})$.
\end{enumerate}
\end{theorem}

The paper is organised as follows. \Cref{sec:prelim} recalls multipole
definitions, describes $\Omega$ in terms of pairs and perfect
matchings, and establishes the Kempe-counting lemmas.
\Cref{sec:five} proves \cref{thm:five-obstructions} and
\cref{cor:kmn-problems}. \Cref{sec:hexagons} proves
\cref{thm:problem79} and \cref{cor:critical}. \Cref{sec:catalogue}
proves \cref{thm:catalogue-reduction}.

\section{Multipoles, colour types, and Kempe counting}\label{sec:prelim}

Following~\citep{KMN13,KMNS24}, a \emph{multipole} $P=(V,E)$ consists
of a finite vertex set $V$ and a finite edge set $E$ in which each
edge has two ends, each either incident with a vertex or free. An end
that is not incident with any vertex is a \emph{free end} (or
\emph{semiedge}). An edge with one free end is a \emph{dangling edge},
and an edge with two free ends is a \emph{free edge} (also called an
\emph{isolated edge}). All multipoles considered here are
\emph{cubic}: every vertex is incident with exactly three edge-ends.
Disconnected multipoles and free edges are permitted throughout. A
\emph{$k$-pole} is a multipole with $k$ free ends, and an
\emph{ordered $k$-pole} $P=P(e_1,\ldots,e_k)$ is a $k$-pole equipped
with a linear ordering of its free ends. Given disjoint ordered
$k$-poles $M(e_1,\ldots,e_k)$ and $N(f_1,\ldots,f_k)$, their
\emph{junction} $M*N$ is the cubic graph obtained from $M\cup N$ by
identifying each free end $e_i$ with $f_i$ (cancelling any free edge
whose two ends are identified). Conversely, \emph{disconnecting} the
edges of a $k$-edge-cut in a cubic graph $G$ yields two ordered
$k$-poles $M$ and $N$ with $G=M*N$.

A \emph{proper $3$-edge-colouring} (or simply \emph{$3$-edge-colouring})
of a multipole $P$ is a map $\varphi\colon E(P)\to\{1,2,3\}$ such that
the three edge-ends incident with each vertex receive pairwise
distinct colours, where each edge-end inherits the colour of its edge.
A multipole is \emph{colourable} if it admits a $3$-edge-colouring,
and \emph{uncolourable} otherwise. Let $\Cals(P)$ be the finite set of
all $3$-edge-colourings of an ordered $k$-pole $P=P(e_1,\ldots,e_k)$.
Each $\varphi\in\Cals(P)$ induces a \emph{colour vector}
\[
  \partial\varphi
  =\varphi(e_1)\varphi(e_2)\cdots\varphi(e_k)
  \in\{1,2,3\}^k,
\]
where $\varphi(e_i)$ denotes the colour of the edge containing $e_i$.
Write $\Vecset(P)=\set{\partial\varphi:\varphi\in\Cals(P)}$.

The symmetric group $S_3$ acts on $\{1,2,3\}^k$ by simultaneously
permuting the colour labels $\{1,2,3\}$. For a colour vector $x$, let
$[x]=\set{\sigma x:\sigma\in S_3}$ be its $S_3$-orbit, and let
$\nu(x)$ be the lexicographically least vector in $[x]$, called its
\emph{colour type} (of degree $k$). The \emph{colour set} of $P$ is
\[
  \Col(P)=\set{\nu(x):x\in\Vecset(P)}.
\]
A set $\mathcal X$ of colour types of degree $k$ is \emph{realisable}
if $\mathcal X=\Col(P)$ for some ordered cubic $k$-pole $P$. Write
$S_3\cdot\mathcal X=\set{\sigma x:x\in\mathcal X,\ \sigma\in S_3}$ for
its $S_3$-saturation. Since permuting the three colours preserves
properness,
\begin{equation}\label{eq:actual-support}
  \Vecset(P)=S_3\cdot\Col(P).
\end{equation}
Two ordered $k$-poles $M$ and $N$ are \emph{colour-disjoint} if
$\Col(M)\cap\Col(N)=\varnothing$; their junction $M*N$ is uncolourable
if and only if $M$ and $N$ are
colour-disjoint~\citep[Proposition~2]{KMN13}.

For a coordinate permutation $\pi\in\Sym(k)$, written as a tuple
$\pi=(p_1,\ldots,p_k)$, we define its action on colour vectors by
\[
  \pi(x_1\cdots x_k)=x_{p_1}\cdots x_{p_k},
\]
so the original position $p_i$ moves to position $i$ (equivalently, an
original position $u$ moves to $\pi^{-1}(u)$). This induces an action
on colour sets by $\pi(\mathcal X)=\set{\nu(\pi x):x\in\mathcal X}$,
commuting with $S_3$. If $P=P(e_1,\ldots,e_k)$, the reordered $k$-pole
$P^\pi:=P(e_{p_1},\ldots,e_{p_k})$ satisfies
$\Vecset(P^\pi)=\pi(\Vecset(P))$ and $\Col(P^\pi)=\pi(\Col(P))$.

We recall the Parity Lemma in its multipole
form~\citep[Lemma~1]{KMN13} (see also~\citep[Lemma~2.1]{KMNS24}),
which applies in particular in the presence of free edges.

\begin{lemma}[Parity Lemma]\label{lem:parity}
In any $3$-edge-colouring $\varphi$ of a cubic $k$-pole
$P=P(e_1,\ldots,e_k)$, the number of free ends receiving any fixed
colour has the same parity as $k$. Equivalently, identifying the
colours $1,2,3$ with the nonzero elements $(0,1),(1,0),(1,1)$ of
$\mathbb Z_2\times\mathbb Z_2$, one has
$\sum_{i=1}^k\varphi(e_i)=0$.
\end{lemma}

A colour type of length $k$ satisfying \cref{lem:parity} is
\emph{admissible} (of degree $k$). For $k=2,4,6$ there are
respectively $1$, $4$, and $31$ admissible colour
types~\citep[Section~3]{KMN13}; henceforth every colour type is
understood to be admissible.

\subsection{Pairs, matchings, and characteristic integers in degree 6}

Write $[6]=\{1,\ldots,6\}$ and abbreviate a pair $\{i,j\}\in\binom{[6]}{2}$
as $ij$. By \cref{lem:parity}, the three colours in an admissible
colour vector of length $6$ occur with multiplicities $6$, $4+2$, or
$2+2+2$. Accordingly, the set $\Omega$ of all $31$ admissible colour
types of degree $6$ partitions into three families:
\begin{itemize}
\item the \emph{monochromatic type} $A=\word{111111}$ ($1$ type);
\item the \emph{bichromatic types} $B_e$, for $e\in\binom{[6]}{2}$,
  where the minority colour occupies the pair $e$ and a second colour
  occupies $[6]\setminus e$ ($15$ types);
\item the \emph{trichromatic types} $T_M$, for a perfect matching $M$
  of $[6]$, where the three equal-colour pairs form $M$ ($15$ types).
\end{itemize}
For example, $B_{45}=\word{111221}$ and
$T_{16\mid 23\mid 45}=\word{122331}$, where $16\mid 23\mid 45$ denotes
$\{\{1,6\},\{2,3\},\{4,5\}\}$. Throughout the paper we fix the
following lexicographic ordering of the $15$ perfect matchings of
$[6]$:
\begin{center}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{}}
$M_{1}$ & $12\mid 34\mid 56$ & $M_{6}$ & $13\mid 26\mid 45$ & $M_{11}$ & $15\mid 24\mid 36$ \\
$M_{2}$ & $12\mid 35\mid 46$ & $M_{7}$ & $14\mid 23\mid 56$ & $M_{12}$ & $15\mid 26\mid 34$ \\
$M_{3}$ & $12\mid 36\mid 45$ & $M_{8}$ & $14\mid 25\mid 36$ & $M_{13}$ & $16\mid 23\mid 45$ \\
$M_{4}$ & $13\mid 24\mid 56$ & $M_{9}$ & $14\mid 26\mid 35$ & $M_{14}$ & $16\mid 24\mid 35$ \\
$M_{5}$ & $13\mid 25\mid 46$ & $M_{10}$ & $15\mid 23\mid 46$ & $M_{15}$ & $16\mid 25\mid 34$
\end{tabular}
\end{center}
For brevity we write $T_i:=T_{M_i}$ for $i\in\{1,\ldots,15\}$. Every
colour set $\mathcal X\subseteq\Omega$ is specified by a triple
$(\alpha;\Gamma;I)$, where $\alpha\in\{0,1\}$ indicates whether
$A\in\mathcal X$, $\Gamma\subseteq\binom{[6]}{2}$ is the edge set of
the \emph{bichromatic graph} of $\mathcal X$ (a simple graph on $[6]$
with $e\in\Gamma\iff B_e\in\mathcal X$), and
$I=\set{i\in\{1,\ldots,15\}:T_i\in\mathcal X}$.

Ordering the $15$ pairs lexicographically as
$e_1=12,\,e_2=13,\,\ldots,\,e_{15}=56$, a direct comparison with
\citep[Table~1]{KMN13} confirms that bit $30$ is $A$, bit $30-j$ is
$B_{e_j}$ ($1\le j\le 15$), and bit $15-i$ is $T_i$ ($1\le i\le 15$).
Thus the decimal encoding of the $31$-bit characteristic vector of
$\mathcal X=(\alpha;\Gamma;I)$ in~\citep[Table~2]{KMN13} is
\begin{equation}\label{eq:mask-formula}
  \chint(\alpha;\Gamma;I)
  =\alpha\,2^{30}+\sum_{e_j\in\Gamma}2^{30-j}+\sum_{i\in I}2^{15-i}.
\end{equation}

\subsection{Kempe cubes, counting rules, and propagation}

For a colour vector $x\in\{1,2,3\}^6$ and a colour pair
$\{r,s\}\subset\{1,2,3\}$, let
$I_{r,s}(x)=\set{i\in[6]:x_i\in\{r,s\}}$. Given a perfect matching $M$
on $I_{r,s}(x)$ and a subset $S\subseteq M$, let $x^S$ be obtained
from $x$ by interchanging colours $r$ and $s$ at both coordinates of
every pair in $S$. The set
\[
  Q_{r,s}(x,M)=\set{x^S:S\subseteq M}
\]
is an \emph{$\{r,s\}$-Kempe cube}. We say that a colour set
$\mathcal X\subseteq\Omega$ is \emph{strongly Kempe-closed} if for
every $x\in S_3\cdot\mathcal X$ and every colour pair
$\{r,s\}\subset\{1,2,3\}$, there exists a perfect matching $M$ on
$I_{r,s}(x)$ such that $Q_{r,s}(x,M)\subseteq S_3\cdot\mathcal X$.
(This strengthens the single-switch \emph{Kempe-closed} condition
of~\citep[Section~3]{KMN13}, which requires only the single-pair
switches $x^{\{e\}}$ for $e\in M$ to remain in $S_3\cdot\mathcal X$.)

\begin{lemma}[Kempe-class decomposition]\label{lem:kempe-decomp}
Let $P$ be an ordered cubic $6$-pole and fix a colour pair $\{r,s\}$.
The set $\Cals(P)$ partitions into equivalence classes $\mathcal O$
such that each class $\mathcal O$ has an associated integer
$c(\mathcal O)\ge 0$ and an $\{r,s\}$-Kempe cube
$Q(\mathcal O)=Q_{r,s}(x,M)\subseteq\Vecset(P)$ of size
$2^{|M|}$, with every vector in $Q(\mathcal O)$ induced by exactly
$2^{c(\mathcal O)}$ colourings in $\mathcal O$. In particular,
$\Col(P)$ is strongly Kempe-closed.
\end{lemma}

\begin{proof}
Attach a distinct auxiliary vertex of degree $1$ to each of the six
free ends of $P$, so that any free edge joins two auxiliary vertices.
For $\varphi\in\Cals(P)$, let $H_\varphi$ be the subgraph formed by
the edges coloured $r$ or $s$ together with their incident vertices.
Every vertex of $P$ has degree $2$ in $H_\varphi$, while an auxiliary
vertex lies in $H_\varphi$ (with degree $1$) precisely when its
coordinate belongs to $I_{r,s}(\partial\varphi)$. The connected
components of $H_\varphi$ therefore consist of $c\ge 0$ even cycles
containing no auxiliary vertex and $p=|I_{r,s}(\partial\varphi)|/2$
alternating paths joining paired auxiliary vertices in
$I_{r,s}(\partial\varphi)$ (the \emph{$\{r,s\}$-Kempe chains} of
$\varphi$, where a path may be a single free edge). These paths define
a perfect matching $M_\varphi$ on $I_{r,s}(\partial\varphi)$.

Interchanging colours $r$ and $s$ on any component of $H_\varphi$
preserves properness, commutes across distinct components, and leaves
the underlying subgraph $H_\varphi$ unchanged. Define the
\emph{$\{r,s\}$-Kempe class} $\mathcal O$ of $\varphi$ as the set of
all colourings obtained by independently switching arbitrary subsets
of the $p+c$ components of $H_\varphi$. These classes partition
$\Cals(P)$. Since the components are nonempty and edge-disjoint,
$|\mathcal O|=2^{p+c}$. Because the $p$ pairs of $M_\varphi$ are
disjoint and interchanging $r$ and $s$ has no fixed point, each of the
$2^p$ distinct vectors in $Q_{r,s}(\partial\varphi,M_\varphi)$ is
induced by exactly $2^c$ colourings in $\mathcal O$. Since every
colouring of $\mathcal O$ lies in $\Cals(P)$, we have
$Q_{r,s}(\partial\varphi,M_\varphi)\subseteq\Vecset(P)=S_3\cdot\Col(P)$.
\end{proof}

For an ordered cubic $6$-pole $P$ and any colour type $y\in\Omega$,
permuting the three colours yields a bijection between the colourings
in $\Cals(P)$ inducing any two colour vectors in $[y]$. We may
therefore define $a$, $b_e$ ($e\in\binom{[6]}{2}$), and $t_M$ (with
$t_i:=t_{M_i}$) to be the number of colourings $\varphi\in\Cals(P)$
inducing one fixed colour vector representing $A$, $B_e$, and $T_M$,
respectively. Every type absent from $\Col(P)$ has count $0$. For each
pair $e\in\binom{[6]}{2}$, write
\[
  \cL_e=\set{B_e}\cup\set{T_M:e\in M}
\]
for the four-element \emph{sector} of colour types in which some
colour occupies precisely the pair $e$.

\begin{lemma}[Rectangle and square rules]\label{lem:rect-sq}
Let $P$ be an ordered cubic $6$-pole with
$\Col(P)\subseteq\mathcal X=(\alpha;\Gamma;I)$.
\begin{enumerate}
\item \emph{(Rectangle rule.)} If $\alpha=0$ (so $A\notin\mathcal X$),
  then there exist nonnegative integers $q_C$, indexed by the
  $4$-cycles $C$ of the graph $\Gamma$, such that
  \begin{equation}\label{eq:rect-rule}
    b_e=\sum_{C\ni e}q_C
    \qquad\text{for every }e\in\binom{[6]}{2}.
  \end{equation}
  In particular, $b_e=0$ whenever $e\notin\Gamma$.
\item \emph{(Square rule.)} For each pair $e\in\binom{[6]}{2}$, let
  $M_r,M_s,M_u$ be the three perfect matchings of $[6]$ containing
  $e$. If $|\cL_e\cap\mathcal X|=1$, then the unique type in
  $\cL_e\cap\mathcal X$ has count $0$. If $|\cL_e\cap\mathcal X|=2$,
  then the two types in $\cL_e\cap\mathcal X$ have equal counts.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{lem:kempe-decomp} with the colour pair $\{1,2\}$. Every
$\{1,2\}$-Kempe class $\mathcal O$ preserves the set of free ends
coloured $3$.

For \textup{(i)}, restrict to the classes $\mathcal O$ in which no
free end carries colour $3$. Each such class has $|I_{1,2}|=6$, so
its matching $M$ consists of three pairs. Since colours $1$ and $2$
each occur an even number of times in every vector of $Q(\mathcal O)$
by \cref{lem:parity}, the number of pairs in $M$ carrying two distinct
colours is even, hence $0$ or $2$. If it were $0$, switching a
suitable subset of $M$ would yield $\word{111111}\in Q(\mathcal O)$,
contradicting $A\notin\mathcal X$. Thus exactly two pairs
$\{p,p'\}$ and $\{q,q'\}$ carry distinct colours, while the third pair
$\{w,z\}$ carries equal colours. In the four vectors of
$Q(\mathcal O)$ where $\{w,z\}$ has colour $1$, colour $2$ occupies
precisely the four pairs $pq,pq',p'q,p'q'$, forming a $4$-cycle $C$ on
$[6]$. Each such vector is the unique representative $x_e^{(1,2)}$ of
$B_e$ with colour $2$ on $e$ and colour $1$ elsewhere, and every edge
of $C$ lies in $\Gamma$ because $Q(\mathcal O)\subseteq S_3\cdot\mathcal X$.
By \cref{lem:kempe-decomp}, $\mathcal O$ contributes $2^{c(\mathcal O)}$
to $b_e=|\set{\varphi\in\Cals(P):\partial\varphi=x_e^{(1,2)}}|$ for
each $e\in E(C)$ and $0$ for $e\notin E(C)$. Letting $q_C$ be the sum
of $2^{c(\mathcal O)}$ over all such classes yielding $C$ gives
\eqref{eq:rect-rule}.

For \textup{(ii)}, restrict to the classes $\mathcal O$ in which
colour $3$ occupies precisely the pair $e$. Each type
$y\in\cL_e=\{B_e,T_{M_r},T_{M_s},T_{M_u}\}$ has exactly two
representatives in $\{1,2,3\}^6$ with colour $3$ on $e$ (obtained by
swapping $1$ and $2$ on $[6]\setminus e$). Thus the total number of
colourings in this sector inducing types $B_e,T_{M_r},T_{M_s},T_{M_u}$
is $2b_e,2t_{M_r},2t_{M_s},2t_{M_u}$. Each class $\mathcal O$ has
$|I_{1,2}|=4$, so $M=\{f,g\}$ has two pairs partitioning
$[6]\setminus e$. By \cref{lem:parity}, either both pairs carry equal
colours, in which case the four vectors of $Q(\mathcal O)$ consist of
the two representatives of $B_e$ and the two representatives of
$T_{\{e,f,g\}}$, or both pairs carry distinct colours (say
$f=\{p,p'\}$, $g=\{q,q'\}$ with $p,q$ coloured $1$ and $p',q'$
coloured $2$), in which case the four vectors consist of the two
representatives of $T_{\{e,pq,p'q'\}}$ and the two representatives of
$T_{\{e,pq',p'q\}}$. In either case, dividing by $2$, the class
$\mathcal O$ adds $2^{c(\mathcal O)}$ to the counts of exactly two
distinct types in $\cL_e$ (both necessarily in $\cL_e\cap\mathcal X$).
Summing over all classes in the sector gives
\[
  (b_e,t_{M_r},t_{M_s},t_{M_u})
  =\sum_{\{y,z\}\in\binom{\cL_e\cap\mathcal X}{2}}s_{yz}(\mathbf e_y+\mathbf e_z)
\]
for nonnegative integers $s_{yz}$. If $|\cL_e\cap\mathcal X|=1$, the
sum is empty and the unique count is $0$; if $|\cL_e\cap\mathcal X|=2$,
both counts equal the single coefficient $s_{yz}$.
\end{proof}

The exact same analysis of $\{1,2\}$-Kempe cubes yields the following
structural rules for strongly Kempe-closed colour sets.

\begin{lemma}[Cube-propagation rules]\label{lem:prop-rules}
Let $\mathcal Y\subseteq\Omega$ be a strongly Kempe-closed colour set
with bichromatic graph $\Gamma(\mathcal Y)$.
\begin{enumerate}
\item For every $e\in\binom{[6]}{2}$, $|\cL_e\cap\mathcal Y|\ne 1$.
  In particular, if $\mathcal Y\subseteq\mathcal X$ and
  $|\cL_e\cap\mathcal X|=2$, then $\mathcal Y$ contains either both
  members of $\cL_e\cap\mathcal X$ or neither (\emph{two-member
  propagation rule}).
\item If $A\in\mathcal Y$, then $\mathcal Y$ contains
  $\{A,B_e,B_f,B_g\}$ for some perfect matching $\{e,f,g\}$ of
  $\Gamma(\mathcal Y)$.
\item If $B_e\in\mathcal Y$, then either $\mathcal Y$ contains
  $\{A,B_e,B_f,B_g\}$ for some perfect matching $\{e,f,g\}$ of
  $\Gamma(\mathcal Y)$, or $\mathcal Y$ contains
  $\set{B_f:f\in E(C)}$ for some $4$-cycle $C$ of $\Gamma(\mathcal Y)$
  containing $e$.
\end{enumerate}
Conversely, a colour set $\mathcal X\subseteq\Omega$ is strongly
Kempe-closed whenever it satisfies \textup{(ii)}, \textup{(iii)}, and
$|\cL_e\cap\mathcal X|\in\{0,2,4\}$ for every $e\in\binom{[6]}{2}$.
\end{lemma}

\begin{proof}
Let $x\in S_3\cdot\mathcal Y$. By $S_3$-symmetry we consider the
colour pair $\{1,2\}$ and a matching $M$ on $I_{1,2}(x)$ with
$Q_{1,2}(x,M)\subseteq S_3\cdot\mathcal Y$. When $|I_{1,2}(x)|=4$ with
colour $3$ on $e$, the proof of \cref{lem:rect-sq}\textup{(ii)} shows
that $Q_{1,2}(x,M)$ projects onto two distinct types in $\cL_e$,
giving \textup{(i)}. When $|I_{1,2}(x)|=6$, the three pairs of $M$
either all carry equal colours---projecting onto $\{A,B_e,B_f,B_g\}$
for $M=\{e,f,g\}$---or contain exactly two pairs carrying distinct
colours---projecting onto $\set{B_f:f\in E(C)}$ for a $4$-cycle $C$.
Starting from $x=\word{111111}$ only the first case occurs, giving
\textup{(ii)}; starting from $x_e^{(1,2)}$ either case occurs with
$e$ included, giving \textup{(iii)}.

For the converse, every pair of distinct types in $\cL_e$ is realised
by a $\{1,2\}$-Kempe cube: $\{B_e,T_{\{e,f,g\}}\}$ arises from
$M=\{f,g\}$ with both pairs carrying equal colours, and
$\{T_{\{e,pq,p'q'\}},T_{\{e,pq',p'q\}}\}$ arises from
$M=\{\{p,p'\},\{q,q'\}\}$ with both pairs carrying distinct colours.
Thus $|\cL_e\cap\mathcal X|\in\{0,2,4\}$ allows $\cL_e\cap\mathcal X$
to be partitioned into pairs coming from $\{1,2\}$-Kempe cubes. The
remaining cases $|I_{1,2}(x)|=2$ (unique matching, preserving the
colour type $B_e$) and $|I_{1,2}(x)|=0$ (trivial cube $\{A\}$) hold
automatically.
\end{proof}

\section{Five unrealisable colour sets}\label{sec:five}

We now prove \cref{thm:five-obstructions} using the exact ordering of
free ends and labels of~\citep[Tables~1--2]{KMN13}. None of the five
sets $\cE_{13},\cE_{14},\cE_{15},\cE_{16},\cE_{28}$ contains $A$
(that is, $\alpha=0$). Using \eqref{eq:mask-formula}, decoding their
decimal characteristic integers from~\citep[Table~2]{KMN13} yields the
bichromatic graphs
\begin{align}
  \Gpr &= \{14,15,16,23,25,26,34,36,45\}
    &&\text{for }\cE_{13},\cE_{14},\cE_{15},\cE_{16},\label{eq:Gpr}\\
  \Gamma_{28} &= \{15,16,23,24,34,36,45,46,56\}
    &&\text{for }\cE_{28},\label{eq:G28}
\end{align}
drawn in \cref{fig:five-graphs}, and the trichromatic types recorded
below (using the global matching list $M_1,\ldots,M_{15}$).

\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}r l ccccc@{}}
\toprule
& matching & $\cE_{13}$ & $\cE_{14}$ & $\cE_{15}$ & $\cE_{16}$ & $\cE_{28}$\\
\midrule
$M_{1}$  & $12\mid 34\mid 56$ & & & & $\dotin$ & \\
$M_{2}$  & $12\mid 35\mid 46$ & & & $\dotin$ & & \\
$M_{3}$  & $12\mid 36\mid 45$ & & & $\dotin$ & $\dotin$ & \\
$M_{4}$  & $13\mid 24\mid 56$ & & $\dotin$ & $\dotin$ & $\dotin$ & $\dotin$\\
$M_{5}$  & $13\mid 25\mid 46$ & & & $\dotin$ & $\dotin$ & $\dotin$\\
$M_{6}$  & $13\mid 26\mid 45$ & & $\dotin$ & & & \\
$M_{7}$  & $14\mid 23\mid 56$ & & $\dotin$ & $\dotin$ & & \\
$M_{8}$  & $14\mid 25\mid 36$ & $\dotin$ & $\dotin$ & & & \\
$M_{9}$  & $14\mid 26\mid 35$ & & $\dotin$ & & $\dotin$ & \\
$M_{10}$ & $15\mid 23\mid 46$ & & & & $\dotin$ & \\
$M_{11}$ & $15\mid 24\mid 36$ & & & & & $\dotin$\\
$M_{12}$ & $15\mid 26\mid 34$ & $\dotin$ & $\dotin$ & $\dotin$ & & \\
$M_{13}$ & $16\mid 23\mid 45$ & $\dotin$ & & & & $\dotin$\\
$M_{14}$ & $16\mid 24\mid 35$ & & $\dotin$ & $\dotin$ & $\dotin$ & \\
$M_{15}$ & $16\mid 25\mid 34$ & & & & & $\dotin$\\
\midrule
\multicolumn{2}{@{}l}{$\chint(\cE_i)$} &
  \scriptsize$259\,391\,628$ &
  \scriptsize$259\,394\,506$ &
  \scriptsize$259\,407\,114$ &
  \scriptsize$259\,415\,138$ &
  \scriptsize$127\,372\,309$\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[htbp]
\centering
\begin{minipage}[b]{0.48\linewidth}\centering
\begin{tikzpicture}[scale=0.92,
  every node/.style={circle,fill=white,inner sep=1.8pt,font=\small}]
\coordinate (a) at (0,1.75);
\coordinate (b) at (-1.52,-0.92);
\coordinate (c) at (1.52,-0.92);
\coordinate (d) at (0,0.62);
\coordinate (e) at (-0.54,-0.30);
\coordinate (f) at (0.54,-0.30);
\draw[blue!50!black,thick] (a)--(b)--(c)--cycle (d)--(e)--(f)--cycle;
\draw[red!65!black,thick] (a)--(d) (b)--(e) (c)--(f);
\node at (a){$1$}; \node at (b){$4$}; \node at (c){$5$};
\node at (d){$6$}; \node at (e){$3$}; \node at (f){$2$};
\end{tikzpicture}\\[4pt]
{\small $\Gpr$ for $\cE_{13},\cE_{14},\cE_{15},\cE_{16}$}
\end{minipage}\hfill
\begin{minipage}[b]{0.48\linewidth}\centering
\begin{tikzpicture}[scale=0.84,
  every node/.style={circle,fill=white,inner sep=1.8pt,font=\small}]
\coordinate (a) at (0,1.75);
\coordinate (b) at (-0.78,0.68);
\coordinate (c) at (0.78,0.68);
\coordinate (d) at (0.78,-0.38);
\coordinate (e) at (-0.78,-0.38);
\coordinate (f) at (0,-1.45);
\draw[blue!50!black,thick]
  (b)--(c)--(d)--(e)--cycle (c)--(e) (a)--(b) (a)--(c) (f)--(d) (f)--(e);
\node at (a){$2$}; \node at (b){$3$}; \node at (c){$4$};
\node at (d){$5$}; \node at (e){$6$}; \node at (f){$1$};
\end{tikzpicture}\\[4pt]
{\small $\Gamma_{28}$ for $\cE_{28}$}
\end{minipage}
\caption{The bichromatic graphs $\Gpr$ and $\Gamma_{28}$. Each graph
contains exactly three $4$-cycles; in the triangular prism $\Gpr$, the
three red edges $16,25,34$ are the spokes.}
\label{fig:five-graphs}
\end{figure}

In what follows, whenever $e\in\Gamma$ belongs to a unique matching
$M_k$ with $T_k\in\cE_i$, \cref{lem:rect-sq}\textup{(ii)} gives
$b_e=t_k$; whenever $e\notin\Gamma$ belongs to exactly two matchings
$M_k,M_\ell$ with $T_k,T_\ell\in\cE_i$, \cref{lem:rect-sq}\textup{(ii)}
gives $t_k=t_\ell$. Every count of a type outside $\cE_i$ is zero.

\subsection{The triangular-prism cases:
  \texorpdfstring{$\cE_{13},\cE_{14},\cE_{15},\cE_{16}$}{E13, E14, E15, E16}}

The graph $\Gpr$ in \eqref{eq:Gpr} is the triangular prism with
triangles $145$ and $236$ and spokes $16,25,34$. Any $4$-cycle in
$\Gpr$ must cross between the two triangles a positive even number of
times; since there are only three spokes, it uses exactly two spokes,
which uniquely determine its remaining two edges. Thus the only
$4$-cycles of $\Gpr$ are
\[
  C_1=\{14,16,34,36\},\quad
  C_2=\{15,16,25,26\},\quad
  C_3=\{23,25,34,45\}.
\]
Let $P$ be an ordered cubic $6$-pole with $\Col(P)\subseteq\cE_i$ for
some $i\in\{13,14,15,16\}$, and let $q_1,q_2,q_3\ge 0$ be the
coefficients of $C_1,C_2,C_3$ given by
\cref{lem:rect-sq}\textup{(i)}. Then
\begin{equation}\label{eq:prism-counts}
\begin{aligned}
  b_{14}=b_{36}&=q_1,& b_{15}=b_{26}&=q_2,& b_{23}=b_{45}&=q_3,\\
  b_{16}&=q_1+q_2,& b_{25}&=q_2+q_3,& b_{34}&=q_1+q_3.
\end{aligned}
\end{equation}

\medskip\noindent\textbf{The set $\cE_{13}$ ($I=\{8,12,13\}$).}
Every edge of $\Gpr$ belongs to a unique matching in $I$. Applying the
square rule and \eqref{eq:prism-counts} yields
\begin{align*}
  q_1 &= b_{14} = t_8    = b_{25} = q_2+q_3,\\
  q_2 &= b_{15} = t_{12} = b_{34} = q_1+q_3,\\
  q_3 &= b_{23} = t_{13} = b_{16} = q_1+q_2.
\end{align*}
Summing gives $q_1+q_2+q_3=2(q_1+q_2+q_3)$. Since $q_1,q_2,q_3\ge 0$,
we get $q_1=q_2=q_3=0$, so all $b_e$ and $t_8,t_{12},t_{13}$ vanish.

\medskip\noindent\textbf{The set $\cE_{14}$ ($I=\{4,6,7,8,9,12,14\}$).}
Unique incidences at $36,25,15,34$ give
\[
  q_1=b_{36}=t_8=b_{25}=q_2+q_3,
  \qquad
  q_2=b_{15}=t_{12}=b_{34}=q_1+q_3.
\]
The absent pairs $13$ and $24$ belong respectively to $\{M_4,M_6\}$
and $\{M_4,M_{14}\}$, so $t_6=t_4=t_{14}$. Unique incidences at $45$
and $16$ then yield
\[
  q_3=b_{45}=t_6=t_4=t_{14}=b_{16}=q_1+q_2.
\]
Summing the three equations forces $q_1=q_2=q_3=0$, so every $b_e=0$
and hence $t_4=t_6=t_8=t_{12}=t_{14}=0$. Moreover, $t_7=b_{23}=0$ by
unique incidence at $23$, and $t_9=t_{14}=0$ at the absent pair $35$.

\medskip\noindent\textbf{The set $\cE_{15}$ ($I=\{2,3,4,5,7,12,14\}$).}
The absent pairs $12$, $46$, and $35$ belong respectively to
$\{M_2,M_3\}$, $\{M_2,M_5\}$, and $\{M_2,M_{14}\}$, giving
$t_3=t_2=t_5=t_{14}$. Together with unique incidences at
$36,25,15,34,45,16$, we obtain
\begin{align*}
  q_1 &= b_{36} = t_3 = t_2 = t_5    = b_{25} = q_2+q_3,\\
  q_2 &= b_{15} = t_{12}             = b_{34} = q_1+q_3,\\
  q_3 &= b_{45} = t_3 = t_2 = t_{14} = b_{16} = q_1+q_2.
\end{align*}
Summing gives $q_1=q_2=q_3=0$, hence every $b_e=0$ and
$t_2=t_3=t_5=t_{12}=t_{14}=0$. Furthermore, $t_7=b_{14}=0$ by unique
incidence at $14$, and $t_4=t_5=0$ at the absent pair $13$.

\medskip\noindent\textbf{The set $\cE_{16}$ ($I=\{1,3,4,5,9,10,14\}$).}
The absent pair $35$ belongs only to $\{M_9,M_{14}\}$, so
$t_9=t_{14}$. Unique incidences at $14$ and $16$ give
\[
  q_1=b_{14}=t_9=t_{14}=b_{16}=q_1+q_2,
\]
whence $q_2=0$. Unique incidences at $23,15,36,45$ then give
\[
  q_3=b_{23}=t_{10}=b_{15}=q_2=0,
  \qquad
  q_1=b_{36}=t_3=b_{45}=q_3=0.
\]
Hence every $b_e=0$, forcing $t_3=t_9=t_{10}=t_{14}=0$, as well as
$t_1=b_{34}=0$ and $t_5=b_{25}=0$ by unique incidences at $34$ and
$25$. Finally, $t_4=t_5=0$ at the absent pair $13$.

\subsection{The set \texorpdfstring{$\cE_{28}$}{E28}}

For $\Gamma_{28}$ in \eqref{eq:G28}, vertex $1$ has degree $2$ with
neighbours $5,6$, whose only other common neighbour is $4$; vertex $2$
has degree $2$ with neighbours $3,4$, whose only other common
neighbour is $6$; and deleting $\{1,2\}$ leaves $K_4$ minus the edge
$35$, which has a unique $4$-cycle. Thus the only $4$-cycles of
$\Gamma_{28}$ are
\[
  C_1=\{15,16,45,46\},\quad
  C_2=\{23,24,36,46\},\quad
  C_3=\{34,36,45,56\}.
\]
Let $P$ be an ordered cubic $6$-pole with $\Col(P)\subseteq\cE_{28}$
(where $I=\{4,5,11,13,15\}$), and let $q_1,q_2,q_3\ge 0$ be the
coefficients of $C_1,C_2,C_3$ in \cref{lem:rect-sq}\textup{(i)}. Then
\begin{align*}
  b_{15}=b_{16}&=q_1,& b_{23}=b_{24}&=q_2,& b_{34}=b_{56}&=q_3,\\
  b_{36}&=q_2+q_3,& b_{45}&=q_1+q_3,& b_{46}&=q_1+q_2.
\end{align*}
Unique incidences at $15,36,23,45$ give
\[
  q_1=b_{15}=t_{11}=b_{36}=q_2+q_3,
  \qquad
  q_2=b_{23}=t_{13}=b_{45}=q_1+q_3.
\]
The absent pair $13$ belongs only to $\{M_4,M_5\}$, so $t_4=t_5$, and
unique incidences at $56$ and $46$ give
\[
  q_3=b_{56}=t_4=t_5=b_{46}=q_1+q_2.
\]
Summing gives $q_1=q_2=q_3=0$, so every $b_e=0$, and unique incidences
at $56,46,15,23,34$ yield $t_4=t_5=t_{11}=t_{13}=t_{15}=0$.

\begin{proof}[Proof of \cref{thm:five-obstructions} and \cref{cor:kmn-problems}]
In each of the five cases $\cE_{13},\cE_{14},\cE_{15},\cE_{16},\cE_{28}$,
every colour type in $\Omega$ has count $0$, so $\Cals(P)=\varnothing$
and $P$ is uncolourable. For \cref{cor:kmn-problems}, if an ordered
cubic $6$-pole $P$ satisfied $\varnothing\ne\Col(P)\subseteq\cE_i$,
then $P$ would be colourable, contradicting
\cref{thm:five-obstructions}. Since each $\cE_i$ is Kempe-closed and
lies in the minimal set-complete family $\cF$
of~\citep[Theorem~2 and Table~2]{KMN13}, this settles Problems~1 and~2
of~\citep{KMN13}.
\end{proof}

\section{Non-removable 6-cycles in snarks}\label{sec:hexagons}

We now apply the $\cE_{13}$ case of \cref{thm:five-obstructions} to
prove \cref{thm:problem79} and \cref{cor:critical}.

\subsection{Induced 6-cycles}

Let $C=v_1v_2\cdots v_6v_1$ be an induced $6$-cycle in a cubic graph
$G$, and let $\delta(C)$ be the $6$-edge-cut consisting of the six
edges with one end-vertex in $V(C)$ and the other in
$V(G)\setminus V(C)$. Disconnecting the six edges of $\delta(C)$
expresses $G$ as the junction $H_6*P_C$ of two ordered $6$-poles: the
\emph{cycle $6$-pole} $H_6$ (following Fiol and
Vilaltella~\bothcite{FV15}), consisting of $C$ together with one
dangling edge at each vertex in the cyclic order $v_1,\ldots,v_6$, and
the \emph{complementary $6$-pole} $P_C$, whose free ends are listed in
the matching cyclic order. (Up to reordering of its free ends, $H_6$
is the atomic $6$-pole $A_7$ of~\citep[Figure~3(g)]{KMN13}, and the
count $|\Col(H_6)|=11$ is also a special case of
\citep[Proposition~7.1]{FV15}.)

Regarding $[6]$ as the vertices of the $6$-cycle $C_6$ with edge set
$E(C_6)=\{12,23,34,45,56,16\}$, define the cyclic distance between
distinct $i,j\in[6]$ by
\[
  d(i,j)=\min\{|i-j|,6-|i-j|\}\in\{1,2,3\}.
\]
The coordinate permutation $\pi=(1,2,4,6,5,3)$ moves old positions
$1,2,3,4,5,6$ to new positions $1,2,6,3,5,4$, sending the two
triangles $145,236$ of $\Gpr$ to $135,246$ and its spokes $16,25,34$
to $14,25,36$. Thus $\pi$ maps $\Gpr$ onto the complement
$\overline{C_6}=\binom{[6]}{2}\setminus E(C_6)$ (all pairs at cyclic
distance $2$ or $3$), and sends the three matchings $M_8,M_{12},M_{13}$
of $\cE_{13}$ to $M_5,M_{11},M_9$ (precisely the three perfect
matchings of $[6]$ whose pairs have cyclic distances $(2,2,3)$). Put
$\Estar:=\pi(\cE_{13})$.

\begin{lemma}[Partition of $\Omega$ around a $6$-cycle]\label{lem:hex-partition}
The colour set of the cycle $6$-pole $H_6$ consists of the $11$ types
\[
  \Col(H_6)=(1;\,E(C_6);\,\{3,7,8,15\}),
\]
namely $A$, the six bichromatic types with $d(e)=1$, the three
trichromatic types with cyclic distances $(1,1,3)$
($M_3,M_7,M_{15}$), and the unique trichromatic type with distances
$(3,3,3)$ ($M_8$). The remaining $20$ colour types in $\Omega$
partition into three disjoint sets:
\begin{enumerate}
\item $\cK=\{T_1,T_{13}\}=\{\word{112233},\word{122331}\}$, the two
  matchings with cyclic distances $(1,1,1)$;
\item $\Estar=\pi(\cE_{13})=(0;\,\overline{C_6};\,\{5,9,11\})$ ($12$
  types);
\item $\cU=\{T_2,T_4,T_6,T_{10},T_{12},T_{14}\}$, the six matchings
  with cyclic distances $(1,2,2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Identify colours $1,2,3$ with the nonzero elements $x,y,x+y$ of
$\mathbb Z_2\times\mathbb Z_2$. Write $g_i$ for the colour of the free
end at $v_i$ and $c_i$ for the colour of the cycle edge $v_iv_{i+1}$
(indices modulo $6$ in $[6]$). Properness at $v_i$ is the recurrence
$c_i=c_{i-1}+g_i$. By \cref{lem:parity}, $\sum_{i=1}^6 g_i=0$, so the
recurrence closes around $C$. Thus $g_1\cdots g_6$ extends to a
$3$-edge-colouring of $H_6$ if and only if some
$c_6\in\mathbb Z_2\times\mathbb Z_2$ avoids all six prefix sums
$0,\,g_1,\,g_1+g_2,\,\ldots,\,g_1+\cdots+g_5$ (ensuring that
$c_1,\ldots,c_6$ are all nonzero).

Under the dihedral group $D_6$ acting on $C_6$, the $31$ colour types
of $\Omega$ fall into nine orbits distinguished by their multiplicity
pattern and sorted cyclic distances:
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}c c c c c@{}}
\toprule
family & distances & representative & orbit size & in $\Col(H_6)$\\
\midrule
$A$   & ---       & \word{111111} & $1$ & yes\\
$B_e$ & $d=1$     & \word{111122} & $6$ & yes\\
$B_e$ & $d=2$     & \word{111212} & $6$ & no\\
$B_e$ & $d=3$     & \word{112112} & $3$ & no\\
$T_M$ & $(1,1,1)$ & \word{112233} & $2$ & no\\
$T_M$ & $(1,2,2)$ & \word{112323} & $6$ & no\\
$T_M$ & $(2,2,3)$ & \word{123213} & $3$ & no\\
$T_M$ & $(1,1,3)$ & \word{112332} & $3$ & yes\\
$T_M$ & $(3,3,3)$ & \word{123123} & $1$ & yes\\
\bottomrule
\end{tabular}
\end{center}
With $1=x$, $2=y$, and $3=x+y$, the sets attained by the six prefix
sums in the nine rows are respectively
\[
\begin{gathered}
  \{0,x\},\quad \{0,x,y\},\\
  \underbrace{\{0,x,y,x+y\},\ldots,\{0,x,y,x+y\}}_{\text{five rows}},\\
  \{0,x,y\},\quad \{0,x,x+y\}.
\end{gathered}
\]
The orbit sizes sum to $1+6+6+3+2+6+3+3+1=31$, so the table exhausts
$\Omega$. Collecting the four extending orbits gives $\Col(H_6)$, and
the remaining five orbits yield $\cK$, $\Estar$, and $\cU$ as listed.
\end{proof}

\begin{lemma}[Elimination of $\cU$]\label{lem:elim-U0}
Let $P$ be an ordered cubic $6$-pole. If
$\Col(P)\subseteq\Estar\cup\cU$, then $\Col(P)\subseteq\Estar$.
\end{lemma}

\begin{proof}
Let $T_M\in\cU$, so $M$ has cyclic distances $(1,2,2)$ and contains a
unique cycle edge $e\in E(C_6)$. Up to a dihedral symmetry of $C_6$,
$e=12$. In the four-element sector $\cL_{12}=\{B_{12},T_1,T_2,T_3\}$,
we have $B_{12}\in\Col(H_6)$, $T_1\in\cK$ (distances $(1,1,1)$), and
$T_3\in\Col(H_6)$ (distances $(1,1,3)$), leaving
$\cL_{12}\cap(\Estar\cup\cU)=\{T_2\}$. By
\cref{lem:rect-sq}\textup{(ii)}, $t_M=0$, so $T_M\notin\Col(P)$.
\end{proof}

\begin{proposition}[Induced non-removable $6$-cycles]\label{prop:induced-core}
Let $G$ be a snark and let $C$ be an induced $6$-cycle in $G$ such
that $G-V(C)$ is $3$-edge-colourable. Then $\defect(G)=3$ and $C$ is a
core hexagon of $G$.
\end{proposition}

\begin{proof}
Write $C=v_1\cdots v_6v_1$ and disconnect $\delta(C)$ to express $G$
as the junction $H_6*P_C$. Any $3$-edge-colouring of $G-V(C)$ extends
to $P_C$: each vertex $w\in V(G)\setminus V(C)$ incident with
$r\in\{1,2,3\}$ dangling edges of $P_C$ has degree $3-r$ in $G-V(C)$,
so we assign to those $r$ dangling edges the $r$ colours absent at $w$
in $G-V(C)$. Hence $P_C$ is colourable.

Since $G=H_6*P_C$ is uncolourable, $\Col(P_C)\cap\Col(H_6)=\varnothing$,
so $\Col(P_C)\subseteq\cK\cup\Estar\cup\cU$ by
\cref{lem:hex-partition}. If $\Col(P_C)\cap\cK=\varnothing$, then
\cref{lem:elim-U0} gives $\Col(P_C)\subseteq\Estar=\pi(\cE_{13})$. The
reordered $6$-pole $P_C^{\pi^{-1}}$ is then colourable with
$\Col(P_C^{\pi^{-1}})\subseteq\cE_{13}$, contradicting
\cref{thm:five-obstructions}.

Therefore $\Col(P_C)\cap\cK\ne\varnothing$. After permuting colours
and, if needed, shifting the cyclic labelling of $C$ by one step,
$P_C$ admits a $3$-edge-colouring inducing $\word{112233}$ on its free
ends. Reattaching the free ends to $v_1,\ldots,v_6$ produces a proper
$3$-edge-colouring $\psi$ of $G-E(C)$ colouring the six edges of
$\delta(C)$ at $v_1,\ldots,v_6$ by $1,1,2,2,3,3$. Defining
\begin{align*}
  F_1 &= \psi^{-1}(1)\cup\{v_3v_4,v_5v_6\},\\
  F_2 &= \psi^{-1}(2)\cup\{v_1v_2,v_5v_6\},\\
  F_3 &= \psi^{-1}(3)\cup\{v_1v_2,v_3v_4\}
\end{align*}
yields a $3$-array of perfect matchings of $G$ whose only uncovered
edges are $v_2v_3,v_4v_5,v_6v_1$ and whose doubly covered edges are
$v_1v_2,v_3v_4,v_5v_6$ (every edge of $G-E(C)$ is simply covered).
Thus $\defect(G)\le 3$. Since every snark satisfies $\defect(G)\ge 3$
\citep[Theorem~3.3]{KMNS24}, we conclude that $\defect(G)=3$, the
$3$-array $\{F_1,F_2,F_3\}$ is optimal, and its core is the induced
$6$-cycle $C$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Non-removable 6-cycles are induced}

We now remove the inducedness hypothesis from
\cref{prop:induced-core}.

\begin{lemma}[$4$-poles from a $6$-cycle with one additional edge]\label{lem:one-extra}
Let $C=v_1\cdots v_6v_1$ be a $6$-cycle in a cubic graph $G$, and
suppose that $G[V(C)]$ has exactly one edge $f\notin E(C)$.
Disconnecting the four edges of $\delta(C)$ splits $G$ into the
ordered $4$-pole $H_f$ on $V(C)$ (consisting of $G[V(C)]$ together
with one dangling edge at each of the four vertices of $C$ not
incident with $f$) and a complementary $4$-pole. Up to a dihedral
symmetry of $C$, the colour set of $H_f$ is as follows:
\begin{center}
\normalfont\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l c l@{}}
\toprule
$f$ & ordering of free ends & $\Col(H_f)$\\
\midrule
$v_1v_2$ (parallel) & $(v_3,v_4,v_5,v_6)$ & $\{\word{1111},\word{1122},\word{1221}\}$\\
$v_1v_3$ & $(v_2,v_4,v_5,v_6)$ & $\{\word{1111},\word{1122},\word{1221}\}$\\
$v_1v_4$ & $(v_2,v_3,v_5,v_6)$ & $\{\word{1111},\word{1122},\word{1212}\}$\\
\bottomrule
\end{tabular}
\end{center}
In particular, $|\Col(H_f)|=3$ in all three cases.
\end{lemma}

\begin{proof}
Write $e_i=v_iv_{i+1}$ for the cycle edges (indices modulo $6$ in
$[6]$), and let $\varphi$ be a $3$-edge-colouring of $H_f$.

Suppose first that $f$ is parallel to $e_1=v_1v_2$. Since $e_1$ and
$f$ receive two distinct colours, properness at $v_1$ and $v_2$ forces
$\varphi(e_2)=\varphi(e_6)$. Permuting colours, set
$\varphi(e_2)=\varphi(e_6)=1$ and $\varphi(e_3)=2$. The admissible
pairs $(\varphi(e_4),\varphi(e_5))$ are $(1,2)$, $(1,3)$, and $(3,2)$,
giving the colour vectors \word{3333}, \word{3322}, and \word{3113},
of colour types \word{1111}, \word{1122}, and \word{1221}.

Next, let $f=v_1v_3$. Permuting colours, set $\varphi(f)=1$ and
$(\varphi(e_6),\varphi(e_1))=(3,2)$. Properness gives
$\varphi(e_2)\ne 2$ at $v_2$ and $\varphi(e_2)\ne 1$ at $v_3$, forcing
$\varphi(e_2)=3$, $\varphi(e_3)=2$, and colour $1$ on the free end at
$v_2$. Along the remaining path, the possible pairs
$(\varphi(e_4),\varphi(e_5))$ are $(1,2)$, $(3,1)$, and $(3,2)$, which
in the displayed order give \word{1331}, \word{1122}, and \word{1111},
yielding the stated three colour types.

Finally, let $f=v_1v_4$. Permuting colours, set $\varphi(f)=1$ and
$(\varphi(e_6),\varphi(e_1))=(3,2)$. At $v_4$, the two incident cycle
edges $e_3,e_4$ receive colours $2$ and $3$. If
$(\varphi(e_3),\varphi(e_4))=(2,3)$, then $\varphi(e_2)\in\{1,3\}$ and
$\varphi(e_5)\in\{1,2\}$ independently, producing the four colour
vectors \word{3322}, \word{3311}, \word{1122}, and \word{1111}, of
colour types \word{1111} and \word{1122}. If
$(\varphi(e_3),\varphi(e_4))=(3,2)$, properness forces
$\varphi(e_2)=\varphi(e_5)=1$ and gives \word{3232}, of colour type
\word{1212}. These cases exhaust all colourings of $H_f$.
\end{proof}

\begin{lemma}[Inducedness]\label{lem:inducedness}
Let $G$ be a snark and let $C$ be a $6$-cycle such that $G-V(C)$ is
$3$-edge-colourable. Then $C$ is induced.
\end{lemma}

\begin{proof}
Let $F=E(G[V(C)])\setminus E(C)$. Since $C$ contributes degree $2$ at
each vertex of $V(C)$ and $G$ is cubic, no loop lies in $G[V(C)]$ and
$F$ is a matching (whose edges may be parallel to edges of $C$). Thus
$|F|\in\{0,1,2,3\}$.

Suppose first that $|F|=1$, with $F=\{f\}$. Up to a dihedral symmetry
of $C$, the edge $f$ is one of the three edges in \cref{lem:one-extra}.
Disconnecting the four edges of $\delta(C)$ expresses $G$ as $H_f*P_f$.
As in the proof of \cref{prop:induced-core}, a $3$-edge-colouring of
$G-V(C)$ extends to $P_f$, so $P_f$ is colourable. Since $G$ is a
snark, $H_f$ and $P_f$ are colour-disjoint. By \cref{lem:one-extra},
$\Col(H_f)$ contains three of the four admissible colour types of
degree $4$, forcing $|\Col(P_f)|=1$. However, every colourable cubic
$4$-pole realises at least two colour types (Chladn\'y and
\v{S}koviera~\bothcite{CS10}, Section~3;
\citep[Proposition~4.1]{FV15}; see also
\citep[Propositions~1 and~3(iii)]{KMN13}), a contradiction.

Now suppose that $|F|=2$. Then $|\delta(C)|=2$, and disconnecting
$\delta(C)$ expresses $G$ as the junction $H*P$ of the $2$-pole $H$ on
$V(C)$ and the complementary $2$-pole $P$. Again $P$ is colourable.
Colouring both edges of $F$ and both dangling edges of $H$ with colour
$1$, and colouring $C$ alternately with colours $2$ and $3$, shows
that $H$ is colourable as well. By \cref{lem:parity}, \word{11} is the
unique admissible colour type of degree $2$, so
$\Col(H)=\Col(P)=\{\word{11}\}$, making $G=H*P$ $3$-edge-colourable, a
contradiction.

Finally, if $|F|=3$, connectedness of $G$ gives $V(G)=V(C)$ and
$E(G)=E(C)\cup F$. Colouring $F$ with one colour and alternating the
other two colours along $C$ gives a $3$-edge-colouring of $G$, again a
contradiction. Therefore $F=\varnothing$ and $C$ is induced.
\end{proof}

\begin{proof}[Proof of \cref{thm:problem79} and \cref{cor:critical}]
\Cref{thm:problem79} follows immediately from \cref{lem:inducedness}
and \cref{prop:induced-core}. For \cref{cor:critical}, the contrapositive
of \cref{thm:problem79} shows that every $6$-cycle in a snark of
defect at least $4$ is removable. Now let $G$ be a critical snark. If
$\defect(G)=3$, then $G$ contains a core hexagon by
\citep[Theorem~3.3]{KMNS24}. Conversely, if $G$ contains any $6$-cycle
$C$, pick an edge $uv\in E(C)$. Since $G$ is critical, $G-\{u,v\}$ is
$3$-edge-colourable, and hence so is its subgraph $G-V(C)$. By
\cref{thm:problem79}, $\defect(G)=3$ and $C$ is a core hexagon.
\end{proof}

\section{Reduction of the set-minimal degree-6 colour sets}\label{sec:catalogue}

We now prove \cref{thm:catalogue-reduction}, accounting for every one
of the $29$ unresolved colour sets $\cE_0,\ldots,\cE_{28}$ in the
minimal set-complete family $\cF$ of~\citep[Theorem~2 and Table~2]{KMN13}.
Throughout this section we use the fixed ordering $M_1,\ldots,M_{15}$,
the triple notation $(\alpha;\Gamma;I)$, and the characteristic-integer
formula \eqref{eq:mask-formula}.

\subsection{Explicit atomic complements for seventeen colour sets}

The five realisable atomic colour sets
$\cA_1,\cA_2,\cA_3,\cA_5,\cA_8\in\cF$ of~\citep[Table~2]{KMN13} have
the following $(\alpha;\Gamma;I)$ descriptions:
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l c l l r@{}}
\toprule
atom & $\alpha$ & bichromatic graph $\Gamma$ & matching indices $I$ & $\chint(\cA_j)$\\
\midrule
$\cA_1$ & $1$ & $\{16,25,34\}$ & $\{15\}$ & $1\,112\,539\,137$\\
$\cA_2$ & $0$ & $\varnothing$ & $\{8,9,11,12,14,15\}$ & $219$\\
$\cA_3$ & $0$ & $\{35,36,45,46\}$ & $\{2,3\}$ & $995\,328$\\
$\cA_5$ & $0$ & $\{35,36,45,46\}$ & $\{10,11,13,14\}$ & $983\,094$\\
$\cA_8$ & $0$ & $\Gpr$ & $\{4,6,7,11,15\}$ & $259\,394\,321$\\
\bottomrule
\end{tabular}
\end{center}
The table below gives, for each of the $17$ sets $\cE_i$
($i\in\{0,\ldots,8,\allowbreak 11,\allowbreak 17,\ldots,20,\allowbreak 24,26,27\}$),
an atomic colour
set $\cA_j$ and an explicit coordinate permutation $\pi\in\Sym(6)$
satisfying $\cE_i\cap\pi(\cA_j)=\varnothing$. (Equivalently, the
$31$-bit binary expansions of $\chint(\cE_i)$ and
$\chint(\pi(\cA_j))$ share no $1$-bit.)

\begin{center}
\small
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}l r c l r@{}}
\toprule
set & $\chint(\cE_i)$ & atom & $\pi$ & $\chint(\pi(\cA_j))$\\
\midrule
$\cE_{0}$  & $15\,275$          & $\cA_1$ & $(1,2,5,4,3,6)$ & $1\,124\,204\,548$\\
$\cE_{1}$  & $986\,027$         & $\cA_1$ & $(1,6,3,4,5,2)$ & $1\,611\,710\,464$\\
$\cE_{2}$  & $1\,003\,880$      & $\cA_1$ & $(1,2,3,4,5,6)$ & $1\,112\,539\,137$\\
$\cE_{3}$  & $1\,003\,955$      & $\cA_1$ & $(1,2,3,4,6,5)$ & $1\,143\,996\,424$\\
$\cE_{4}$  & $1\,005\,470$      & $\cA_1$ & $(1,2,3,4,5,6)$ & $1\,112\,539\,137$\\
$\cE_{5}$  & $107\,940\,770$    & $\cA_1$ & $(1,6,3,4,5,2)$ & $1\,611\,710\,464$\\
$\cE_{6}$  & $108\,429\,655$    & $\cA_1$ & $(1,6,2,4,5,3)$ & $1\,611\,210\,752$\\
$\cE_{7}$  & $108\,429\,708$    & $\cA_1$ & $(1,6,2,4,5,3)$ & $1\,611\,210\,752$\\
$\cE_{8}$  & $108\,431\,226$    & $\cA_1$ & $(1,6,2,4,5,3)$ & $1\,611\,210\,752$\\
$\cE_{11}$ & $108\,454\,116$    & $\cA_3$ & $(5,6,3,4,1,2)$ & $427\,821\,312$\\
$\cE_{17}$ & $1\,112\,539\,354$ & $\cA_3$ & $(1,2,3,4,5,6)$ & $995\,328$\\
$\cE_{18}$ & $1\,112\,542\,108$ & $\cA_3$ & $(1,2,3,4,5,6)$ & $995\,328$\\
$\cE_{19}$ & $1\,112\,554\,410$ & $\cA_8$ & $(2,6,3,1,5,4)$ & $898\,090\,005$\\
$\cE_{20}$ & $1\,113\,522\,412$ & $\cA_2$ & $(6,2,3,4,5,1)$ & $27\,651$\\
$\cE_{24}$ & $1\,113\,545\,730$ & $\cA_5$ & $(3,6,1,2,5,4)$ & $606\,118\,240$\\
$\cE_{26}$ & $1\,186\,490\,916$ & $\cA_2$ & $(1,2,3,4,5,6)$ & $219$\\
$\cE_{27}$ & $112\,984\,273$    & $\cA_1$ & $(1,2,6,4,5,3)$ & $1\,346\,438\,144$\\
\bottomrule
\end{tabular}
\end{center}
In each case, every ordered $6$-pole $P$ with
$\Col(P)\subseteq\cE_i$ joins with the reordered atomic $6$-pole
$A_j^\pi$ to form an uncolourable cubic graph (confirming the
corresponding entries of~\citep[Table~2]{KMN13}).

\subsection{No colourable complement for \texorpdfstring{$\cE_{25}$}{E25}}

\begin{proposition}\label{prop:e25}
Let $\tau=(1,4,5,6,3,2)\in\Sym(6)$. Then
\begin{equation}\label{eq:e25-comp}
  \Omega\setminus\cE_{25}=\tau(\cE_{15}).
\end{equation}
Consequently, no colourable ordered cubic $6$-pole $Q$ satisfies
$\Col(Q)\cap\psi(\cE_{25})=\varnothing$ for any $\psi\in\Sym(6)$. In
particular, no ordered cubic $6$-pole $P$ with
$\cE_{25}\subseteq\Col(P)$ is colour-disjoint from a colourable
$6$-pole.
\end{proposition}

\begin{proof}
Since $\tau$ moves old positions $1,2,3,4,5,6$ to new positions
$1,6,5,2,3,4$, applying $\tau$ directly to
$\cE_{15}=(0;\,\Gpr;\,\{2,3,4,5,7,12,14\})$ yields
\begin{align*}
  \cE_{25}
    &= (1;\,\{15,16,24,26,34,35\};\,\{2,3,4,6,7,8,10,15\}),\\
  \tau(\cE_{15})
    &= (0;\,\{12,13,14,23,25,36,45,46,56\};\,\{1,5,9,11,12,13,14\}).
\end{align*}
The two bichromatic edge sets partition $\binom{[6]}{2}$, the two
matching-index sets partition $\{1,\ldots,15\}$, and $\alpha$ takes
opposite values. (Equivalently, $\chint(\cE_{25})=1\,186\,479\,009$
and $\chint(\tau(\cE_{15}))=961\,004\,638$ share no $1$-bit in binary
and sum to $2^{31}-1$.) This establishes \eqref{eq:e25-comp}.

If a colourable ordered cubic $6$-pole $Q$ satisfied
$\Col(Q)\cap\psi(\cE_{25})=\varnothing$, then
$\Col(Q)\subseteq\psi(\Omega\setminus\cE_{25})=\psi(\tau(\cE_{15}))$,
so the reordered $6$-pole $(Q^{\psi^{-1}})^{\tau^{-1}}$ would be colourable
with colour set contained in $\cE_{15}$, contradicting
\cref{thm:five-obstructions}. If $\cE_{25}\subseteq\Col(P)$ and
$\Col(P)\cap\Col(Q)=\varnothing$, then
$\Col(Q)\cap\cE_{25}=\varnothing$, so $Q$ is uncolourable.
\end{proof}

Note that \cref{prop:e25} leaves open whether $\cE_{25}$ itself is
realisable by a $6$-pole; it shows that any such $6$-pole would admit
no colourable colour-disjoint complement, and hence could not occur as
a colourable factor in a $6$-decomposition of a snark.

\subsection{The six remaining sets and complement identities}

Set
\begin{align*}
  \Gamma_0  &= \{15,16,25,26,34,36,45,56\},\\
  \Gamma_0' &= \{16,25,34,35,36,45,46\},
\end{align*}
depicted in \cref{fig:residual-graphs}. Decoding~\citep[Table~2]{KMN13}
via \eqref{eq:mask-formula}, the six remaining colour sets are:
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l c c l r@{}}
\toprule
set & $\alpha$ & $\Gamma$ & matching indices $I$ & $\chint(\cE_i)$\\
\midrule
$\cE_{9}$  & $0$ & $\Gamma_0$  & $\{2,3,7,9,10,15\}$          & $108\,441\,953$\\
$\cE_{10}$ & $0$ & $\Gamma_0$  & $\{2,3,7,8,10,11,12,14\}$    & $108\,442\,042$\\
$\cE_{12}$ & $0$ & $\Gamma_0$  & $\{1,2,4,6,7,8,10,14\}$      & $108\,456\,866$\\
$\cE_{23}$ & $1$ & $\Gamma_0'$ & $\{1,3,4,6,8,9,10,11,13\}$   & $1\,113\,545\,460$\\
$\cE_{22}$ & $1$ & $\Gamma_0'$ & $\{1,3,7,8,10,11,14\}$       & $1\,113\,543\,090$\\
$\cE_{21}$ & $1$ & $\Gamma_0'$ & $\{4,6,7,8,10,12,14\}$       & $1\,113\,525\,162$\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[htbp]
\centering
\begin{minipage}[b]{0.48\linewidth}\centering
\begin{tikzpicture}[scale=0.95,
  every node/.style={circle,fill=white,inner sep=1.8pt,font=\small}]
\coordinate (v5) at (-1.5,0);
\coordinate (v6) at (1.5,0);
\coordinate (v1) at (0,1.25);
\coordinate (v2) at (0,0.55);
\coordinate (v4) at (-0.55,-0.95);
\coordinate (v3) at (0.55,-0.95);
\draw[blue!50!black,thick]
  (v5)--(v1)--(v6) (v5)--(v2)--(v6);
\draw[red!65!black,thick]
  (v5)--(v6) (v5)--(v4)--(v3)--(v6);
\node at (v5){$5$}; \node at (v6){$6$};
\node at (v1){$1$}; \node at (v2){$2$};
\node at (v4){$4$}; \node at (v3){$3$};
\end{tikzpicture}\\[4pt]
{\small $\Gamma_0$ for $\cE_9,\cE_{10},\cE_{12}$}
\end{minipage}\hfill
\begin{minipage}[b]{0.48\linewidth}\centering
\begin{tikzpicture}[scale=0.95,
  every node/.style={circle,fill=white,inner sep=1.8pt,font=\small}]
\coordinate (v1) at (-1.85,0.75);
\coordinate (v6) at (-0.75,0.75);
\coordinate (v3) at (0.75,0.75);
\coordinate (v4) at (-0.75,-0.75);
\coordinate (v5) at (0.75,-0.75);
\coordinate (v2) at (1.85,-0.75);
\draw[blue!50!black,thick] (v1)--(v6) (v5)--(v2) (v3)--(v4);
\draw[red!65!black,thick] (v6)--(v3)--(v5)--(v4)--(v6);
\node at (v1){$1$}; \node at (v6){$6$};
\node at (v3){$3$}; \node at (v4){$4$};
\node at (v5){$5$}; \node at (v2){$2$};
\end{tikzpicture}\\[4pt]
{\small $\Gamma_0'$ for $\cE_{23},\cE_{22},\cE_{21}$}
\end{minipage}
\caption{The bichromatic graphs $\Gamma_0$ and $\Gamma_0'$ of the six
remaining sets. Blue and red highlight the edge sets of the two forced
blocks $U$ and $V$, respectively.}
\label{fig:residual-graphs}
\end{figure}

\Needspace{6\baselineskip}
Put
\[
  \rho=(3,4,6,5,1,2),\qquad \sigma=(3,4,5,6,2,1).
\]
Here $\rho$ sends positions $1,\ldots,6$ to $5,6,1,2,4,3$,
respectively, and $\sigma$ sends them to $6,5,1,2,3,4$. Applying
$\rho$ and $\sigma$ directly to the table above maps $\Gamma_0'$ in
all three cases onto
\[
  \overline{\Gamma_0}=\binom{[6]}{2}\setminus\Gamma_0
  =\{12,13,14,23,24,35,46\},
\]
keeps $\alpha=1$, and produces the matching-index sets
\begin{center}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}l l@{}}
\toprule
image & matching indices\\
\midrule
$\rho(\cE_{23})$   & $\{1,4,5,6,8,11,12,13,14\}$\\
$\rho(\cE_{22})$   & $\{1,4,5,6,9,13,15\}$\\
$\sigma(\cE_{21})$ & $\{3,5,9,11,12,13,15\}$\\
\bottomrule
\end{tabular}
\end{center}
Each index set is the exact complement in $\{1,\ldots,15\}$ of the
corresponding set for $\cE_9$, $\cE_{10}$, and $\cE_{12}$, giving the
three complement identities
\begin{equation}\label{eq:three-comp}
  \rho(\cE_{23})=\Omega\setminus\cE_9,\qquad
  \rho(\cE_{22})=\Omega\setminus\cE_{10},\qquad
  \sigma(\cE_{21})=\Omega\setminus\cE_{12}.
\end{equation}

\subsection{Minimality and forced complements}

\begin{lemma}[Minimality of the six remaining sets]\label{lem:six-minimal}
Each of the six colour sets
$\cE_9,\cE_{10},\cE_{12},\cE_{23},\cE_{22},\cE_{21}$ is strongly
Kempe-closed and contains no proper nonempty strongly Kempe-closed
subset.
\end{lemma}

\begin{proof}
First identify two forced blocks $U$ and $V$ for each bichromatic
graph (\cref{fig:residual-graphs}).
\begin{itemize}
\item For $\cE_9,\cE_{10},\cE_{12}$, we have $\alpha=0$, and
  $\Gamma_0$ consists of four internally disjoint paths between $5$
  and $6$, of lengths $1,2,2,3$. The only $4$-cycles combine paths of
  lengths $(2,2)$ or $(1,3)$, giving the two edge-disjoint $4$-cycles
  \[
    U=\{B_{15},B_{16},B_{25},B_{26}\},\qquad
    V=\{B_{34},B_{36},B_{45},B_{56}\}.
  \]
  By \cref{lem:prop-rules}\textup{(iii)}, any strongly Kempe-closed
  subset $\mathcal Y$ of $\cE_9,\cE_{10}$, or $\cE_{12}$ contains each
  of $U$ and $V$ either entirely or not at all.

\item For $\cE_{23},\cE_{22},\cE_{21}$, we have $\alpha=1$. Vertices
  $1$ and $2$ have degree $1$ in $\Gamma_0'$, forcing edges $16$ and
  $25$ in every perfect matching and hence leaving the unique perfect
  matching $\{16,25,34\}$. Deleting $\{1,2\}$ leaves $K_4$ minus the
  edge $56$, which has the unique $4$-cycle $\{35,36,45,46\}$. Set
  \[
    U=\{A,B_{16},B_{25},B_{34}\},\qquad
    V=\{B_{35},B_{36},B_{45},B_{46}\}.
  \]
  In any strongly Kempe-closed subset $\mathcal Y$ of
  $\cE_{23},\cE_{22}$, or $\cE_{21}$, \cref{lem:prop-rules}\textup{(ii)}--\textup{(iii)}
  show that every element of $U$ forces the entire block $U$ (none of
  $16,25,34$ lies in a $4$-cycle of $\Gamma_0'$), and every element of
  $V$ forces the entire block $V$ (none of $35,36,45,46$ lies in a
  perfect matching of $\Gamma_0'$).
\end{itemize}

For each of the six sets $\cE_i$, direct inspection shows that
$|\cL_e\cap\cE_i|\in\{0,2,4\}$ for all $e\in\binom{[6]}{2}$, so
$\cE_i$ itself is strongly Kempe-closed by the converse in
\cref{lem:prop-rules}.

To prove inclusion-minimality, let $\mathcal Y\subseteq\cE_i$ be a
nonempty strongly Kempe-closed subset. Contract each of the two forced
blocks to a single symbol $U$ or $V$. The table below displays a
spanning tree on $\{U,V\}\cup\set{T_k:k\in I}$. Each entry $p{-}q:e$
indicates that $\cL_e\cap\cE_i$ consists of exactly two types,
corresponding to $p$ and $q$ (taking $B_e$ when $p$ or $q$ is $U$ or
$V$).
\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l p{0.82\linewidth}@{}}
\toprule
set & spanning propagation tree\\
\midrule
$\cE_{9}$  & $T_{2}{-}T_{3}:12$, $T_{3}{-}V:36$, $T_{7}{-}V:56$,
  $T_{9}{-}U:26$, $T_{10}{-}U:15$, $T_{15}{-}U:16$, $T_{15}{-}V:34$.\\
$\cE_{10}$ & $T_{2}{-}T_{3}:12$, $T_{3}{-}V:45$, $T_{7}{-}V:56$,
  $T_{8}{-}U:25$, $T_{10}{-}T_{7}:23$, $T_{11}{-}T_{14}:24$,
  $T_{12}{-}U:26$, $T_{12}{-}V:34$, $T_{14}{-}U:16$.\\
$\cE_{12}$ & $T_{1}{-}V:34$, $T_{2}{-}T_{1}:12$, $T_{4}{-}T_{6}:13$,
  $T_{6}{-}U:26$, $T_{6}{-}V:45$, $T_{7}{-}T_{8}:14$, $T_{8}{-}U:25$,
  $T_{10}{-}U:15$, $T_{14}{-}U:16$.\\
$\cE_{23}$ & $T_{1}{-}U:34$, $T_{3}{-}T_{1}:12$, $T_{4}{-}T_{1}:56$,
  $T_{6}{-}T_{9}:26$, $T_{8}{-}U:25$, $T_{8}{-}T_{9}:14$,
  $T_{9}{-}V:35$, $T_{10}{-}V:46$, $T_{11}{-}T_{10}:15$,
  $T_{13}{-}U:16$.\\
$\cE_{22}$ & $T_{1}{-}U:34$, $T_{3}{-}V:45$, $T_{7}{-}T_{1}:56$,
  $T_{8}{-}U:25$, $T_{10}{-}V:46$, $T_{11}{-}T_{14}:24$,
  $T_{14}{-}U:16$, $T_{14}{-}V:35$.\\
$\cE_{21}$ & $T_{4}{-}T_{6}:13$, $T_{6}{-}V:45$, $T_{7}{-}T_{8}:14$,
  $T_{8}{-}U:25$, $T_{8}{-}V:36$, $T_{10}{-}V:46$, $T_{12}{-}U:34$,
  $T_{14}{-}U:16$.\\
\bottomrule
\end{tabular}
\end{center}
By the two-member propagation rule (\cref{lem:prop-rules}\textup{(i)}),
each edge of the tree forces its two end-vertices either both to lie
in $\mathcal Y$ or both to be absent from $\mathcal Y$. Since each
tree is connected and spans $\{U,V\}\cup\set{T_k:k\in I}$, and
$\mathcal Y$ is nonempty, we obtain $\mathcal Y=\cE_i$.
\end{proof}

\begin{proposition}[Forced complements]\label{prop:exact-partners}
Let $(\mathcal X,\mathcal Y)$ be one of the three complementary pairs
$(\cE_9,\rho(\cE_{23}))$, $(\cE_{10},\rho(\cE_{22}))$, or
$(\cE_{12},\sigma(\cE_{21}))$. Suppose $P$ and $Q$ are colourable
ordered cubic $6$-poles with $\Col(P)\cap\Col(Q)=\varnothing$. If
$\mathcal X\subseteq\Col(P)$ or $\Col(Q)\subseteq\mathcal Y$, then
$\Col(P)=\mathcal X$ and $\Col(Q)=\mathcal Y$. Symmetrically, if
$\mathcal Y\subseteq\Col(Q)$ or $\Col(P)\subseteq\mathcal X$, then
$\Col(P)=\mathcal X$ and $\Col(Q)=\mathcal Y$.
\end{proposition}

\begin{proof}
Suppose $\mathcal X\subseteq\Col(P)$ or $\Col(Q)\subseteq\mathcal Y$.
In the first case, $\Col(P)\cap\Col(Q)=\varnothing$ and
\eqref{eq:three-comp} give
$\Col(Q)\subseteq\Omega\setminus\Col(P)\subseteq\Omega\setminus\mathcal X=\mathcal Y$.
Thus in both cases $\varnothing\ne\Col(Q)\subseteq\mathcal Y$. By
\cref{lem:kempe-decomp}, $\Col(Q)$ is strongly Kempe-closed, so
\cref{lem:six-minimal} (together with $\Sym(6)$-invariance of strong
Kempe closure) forces $\Col(Q)=\mathcal Y$. Then
$\varnothing\ne\Col(P)\subseteq\Omega\setminus\mathcal Y=\mathcal X$,
and applying \cref{lem:six-minimal} to $\mathcal X$ gives
$\Col(P)=\mathcal X$. The symmetric statement follows by exchanging
$(\mathcal X,P)$ and $(\mathcal Y,Q)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:catalogue-reduction}]
The four listed sets of indices are pairwise disjoint and have total
size $5+17+1+6=29$, exhausting $\cE_0,\ldots,\cE_{28}$. Part~\textup{(i)} is \cref{thm:five-obstructions}; part~\textup{(ii)}
is given by the table in Section~5.1; part~\textup{(iii)} is
\cref{prop:e25}; and part~\textup{(iv)} combines \eqref{eq:three-comp},
\cref{lem:six-minimal}, and \cref{prop:exact-partners}.
\end{proof}

\begin{remark}\label{rem:scope}
\Cref{thm:catalogue-reduction} addresses the $29$ colour sets
$\cE_0,\ldots,\cE_{28}$ of the minimal set-complete family
$\cF=\{\cA_1,\ldots,\cA_9,\cE_0,\ldots,\cE_{28}\}$ determined
in~\citep[Theorem~2]{KMN13}. For any colour-open colourable $6$-pole
$P$ (that is, one whose colour set is disjoint from some nonempty
Kempe-closed colour set; in particular, any colourable factor in a
$6$-decomposition of a snark), set-completeness of $\cF$ yields some
$\mathcal B\in\cF$ and $\psi\in\Sym(6)$ with
$\Col(P)\cap\psi(\mathcal B)=\varnothing$, that is,
$\psi(\mathcal B)\subseteq\Omega\setminus\Col(P)$. For
$\mathcal B=\cE_{25}$, \cref{prop:e25} excludes this case; for
$\mathcal B\in\{\cE_9,\cE_{10},\cE_{12},\cE_{21},\cE_{22},\cE_{23}\}$,
\cref{lem:six-minimal,prop:exact-partners} force
$\Col(P)=\psi(\Omega\setminus\mathcal B)$ and any colourable $6$-pole
$Q$ colour-disjoint from $P$ to satisfy $\Col(Q)=\psi(\mathcal B)$.
For the remaining sets $\mathcal B\in\cF$, the inclusion
$\psi(\mathcal B)\subseteq\Omega\setminus\Col(P)$ allows $\Col(P)$
(and any colourable $6$-pole $Q$ colour-disjoint from $P$) to be
strictly larger realisable colour sets outside $\cF$ (such as those of
the irreducible $6$-poles $A_{10},\ldots,A_{14},A_1^+$
in~\citep[Table~3]{KMN13}). Whether any of the remaining $24$ sets in
$\{\cE_0,\ldots,\cE_{28}\}$ is realisable remains open.
\end{remark}

\Needspace{10\baselineskip}
\begingroup
\titlespacing*{\section}{0pt}{1.1\baselineskip}{0.4\baselineskip}
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{0pt}

\endgroup
\end{document}